\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in,headheight=16pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,fancyhdr}
\definecolor{pine}{RGB}{10,89,84}
\usepackage[colorlinks,allcolors=pine,pdftitle={Continuous families of complex Hadamard matrices at infinitely many prime orders},pdfauthor={Jeffery Kline}]{hyperref}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Continuous families of complex Hadamard matrices\\at infinitely many prime orders\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small January 2, 2027\\[3pt]Version 1.2.0\quad\href{https://doi.org/10.5281/zenodo.25900426}{doi:10.5281/zenodo.25900426}\\[2pt]First public release and DOI: January 2, 2027 (UTC)\par}
\end{center}
\vspace{6pt}
\begin{abstract}
A complex Hadamard matrix of order $n$ is an $n\times n$ matrix with entries of modulus one whose rows are pairwise orthogonal. Equivalence allows permuting rows and columns and multiplying them by unimodular scalars. A continuous family with $k$ independent parameters is a real analytic map from an open box in $\mathbb R^k$ into these matrices that embeds the box into the equivalence classes. Composite orders always have such families. Popa conjectured that prime orders have only finitely many classes, and Haagerup showed that orders $2$, $3$ and $5$ have only one.

Before this work, continuous families were known at a handful of prime orders, among them Petrescu's at $7$, $13$, $19$ and $31$ and Szőllősi's at $17$ in December 2026. We give infinitely many primes $p$ where the number of independent parameters grows linearly in $p$: for all large $X$, at least $(X/\log X)\exp(-C\,4^{\log^{\ast} X})$ primes $p\le X$ carry a family with at least $(1-o(1))p/7$ parameters, where $C$ is an absolute constant and $\log^{\ast}$ counts iterated binary logarithms. The work also answers a sharp question about how little a matrix can change. Each parameter moves exactly $p+1$ entries, and at most $p$ changes yield at most two classes, the matrix's and its adjoint's.

The families start from a real Hadamard matrix of order $p+1$ in which many sets of eight columns carry the rows of the $8\times8$ Walsh matrix. Deleting a row and a column and rotating the entries gives order $p$, where a one-parameter block of order seven replaces each set. These real matrices come from new generalized Hadamard matrices over $(\mathbb Z/2)^3$. Lean~4 verifies the statement about at most $p$ changes and that the replacement on disjoint frames gives complex Hadamard matrices.
\end{abstract}

\section*{Introduction}

A complex Hadamard matrix of order $n$ is an $n\times n$ matrix $H$ with entries on the unit circle and $HH^*=nI$. Real Hadamard matrices are the examples with entries $\pm1$, and the Fourier matrix $F_n=(\zeta^{jk})$, $\zeta=e^{2\pi i/n}$, exists at every order. Two complex Hadamard matrices are equivalent if one is obtained from the other by permuting rows and columns and multiplying them by unimodular scalars. In operator algebras a complex Hadamard matrix of order $n$ corresponds to a pair of orthogonal maximal abelian subalgebras of the $n\times n$ matrices \cite{Haagerup,TZguide}.

At a composite order $n=ab$ there are always continuous families of pairwise inequivalent matrices, for instance by inserting free phases into the tensor product $F_a\otimes F_b$ (Di\c{t}\u{a}'s construction \cite{Dita}). Prime orders behave differently. Popa conjectured that each prime order has only finitely many equivalence classes \cite{Szo17}, and Haagerup showed that at orders $2$, $3$ and $5$ every complex Hadamard matrix is equivalent to the Fourier matrix \cite{Haagerup,TZguide}. The Fourier matrix of prime order lies on no continuous family; Sz\H{o}ll\H{o}si credits this to Petrescu \cite[Theorems 3.1.1--3.1.2]{SzoThesis}. Petrescu disproved the conjecture in 1997 with one-parameter families at $7$, $13$, $19$ and $31$ \cite{Petrescu}, and Tadej and \.Zyczkowski also report $79$ \cite{TZguide}. In December 2026 Sz\H{o}ll\H{o}si constructed a family at $17$, ``for the first time in a prime dimension congruent to 5 modulo 6'' \cite{Szo17}. Each of these is a construction at one prime.

\subsection*{Results}

We prove that infinitely many primes carry continuous families, and that the number of independent parameters can grow linearly in the prime (Theorem~\ref{p1:primes}). For all large $X$, at least $X\exp(-C\log X/\log\log X)$ primes $p$ in $(X/2,X]$ carry a family with at least $(1-o(1))(p+1)/7$ independent parameters. Theorem~\ref{p1:stronger} raises the count to $(X/\log X)\exp(-C4^{\ell(X)})$, where $\ell(X)$ is the number of binary logarithms needed to bring $X$ to at most two. Its proof transfers Kolpakov's recursion for real Hadamard orders \cite{Kolpakov} to our arrays. Here $k$ \emph{independent parameters} means a real analytic family on an open box of $k$ angles whose dephasing is an embedding of rank $k$ and whose map to equivalence classes is a topological embedding. For infinitely many primes with $(p+1)/8$ parameters, classical results suffice: Linnik's theorem on the least prime in an arithmetic progression and an elementary version of our construction. The external estimates used for Theorems~\ref{p1:frames}--\ref{p1:primes} are classical or due to Krenn, Suppakitpaisarn and Wagner \cite{KSW}; Theorem~\ref{p1:stronger} also uses a theorem of Drappeau and Shao \cite{DS}. The operations adapted from recent work are proved here.

Each parameter changes exactly $p+1$ entries, on supports disjoint from those of the other parameters. This is the least possible. Crnkovi\'c, Egan and \v{S}vob showed that two distinct complex Hadamard matrices of order $n$ differ in at least $n$ entries \cite{CES}. At prime order we show that changing at most $p$ entries of any complex Hadamard matrix $H$ gives a matrix equivalent to $H$ or to $H^*$ (Theorem~\ref{p1:two}). So a continuous change of equivalence class must move at least $p+1$ entries, and our families attain this along every coordinate. At real Hadamard orders $n\ge4$, by contrast, families in which a parameter moves exactly $n$ entries are classical; Burdette and Nicoar\u{a} classify the three-entry patterns with infinitely many normalized realizations \cite{BN}.

\subsection*{The construction}

Start with a real Hadamard matrix of order $N=p+1$ whose first row and column are all ones. Delete them, leaving the core $K$, and put $A=\alpha K+itJ$ with $t=N^{-1/2}$, $\alpha=\sqrt{1-t^2}$ and $J$ the all-ones matrix. This is a complex Hadamard matrix of order $p$ with two distinct entries, a form studied by Sz\H{o}ll\H{o}si \cite[Theorem 3.4.5]{SzoThesis}. Suppose seven columns of the real matrix, together with its first column, show only rows of the $8\times8$ Walsh matrix; we call this a \emph{frame}. On the seven columns of a frame the rows of $A$ take only eight values, one of them constant. We keep the constant rows and replace each of the other seven values by the corresponding row of $\eta P(v)$, where $P(v)$ is an explicit $7\times7$ matrix in the spirit of Petrescu's arrays, with one free unimodular parameter $v$, and the unimodular factor $\eta$ matches its line sums to those of the rows it replaces. The result is still complex Hadamard, and frames with disjoint nonborder columns can be changed independently (Theorem~\ref{p1:frames}). When $p+1>8$ a frame forces $16\mid p+1$ (Proposition in Section~\ref{sec:support}), so this route reaches asymptotically at most one eighth of the primes.

To obtain many frames we use a generalized Hadamard matrix over $G=(\mathbb Z/2)^3$ of order $n$: an $n\times n$ array over $G$ whose image under each of the seven nontrivial characters is a real Hadamard matrix. Expanding it as in Wang and Wu's construction of mixed orthogonal arrays \cite{WangWu,Pang} gives a real Hadamard matrix of order $8n$ with $n$ disjoint frames, and the construction can be repeated inside. Theorem~\ref{p1:gh} supplies these arrays for every odd $u\ge1$ and every $e\ge E(u)$, where $E(u)=O(\log u/\log\log u)$ as $u\to\infty$. Its proof adapts the ordinary operations of Kolpakov \cite[Lemmas 4--5]{Kolpakov}, which Young recalls \cite[Section 2.1]{Young}: polynomial products, block insertions and cyclic evaluations for real Hadamard matrices. The new ingredient is a split table: a generalized Hadamard matrix of order $128$ over $G$ whose four quarters are again generalized Hadamard, which provides in all seven characters at once the cancellation that a single minus sign provides for real matrices. A sparse representation theorem of Krenn, Suppakitpaisarn and Wagner \cite{KSW}, used for real Hadamard matrices by Mark \cite{Mark}, controls the power of two. Gallagher's large-sieve estimate \cite{Gallagher,MV} then counts primes $p\equiv-1$ modulo a large power of two.

\subsection*{What may be reused}

Theorem~\ref{p1:frames} turns any real Hadamard matrix of order $N$ with $k$ disjoint frames into $k$ independent parameters at order $N-1$, whether or not $N-1$ is prime. Theorem~\ref{p1:gh} is a statement about generalized Hadamard matrices over a fixed group of order eight and may be of use elsewhere. The first prime our construction reaches beyond the orders listed above is $47$, from the Walsh matrix of order four and Paley's matrix of order twelve. At $127$ the construction gives $17$ parameters, the most any family of disjoint frames can give at that order (Section~\ref{sec:small}).

\subsection*{What the theorems do not say}

The primes selected in Theorem~\ref{p1:primes} satisfy $p\equiv-1$ modulo a power of two that grows with $p$, so they have relative density zero among the primes. Frames need $16\mid p+1$ when $p+1>8$, so primes in other classes need a different mechanism. Whether every sufficiently large prime carries a family remains open. We give lower bounds for the dimension of families, not the dimension of the space of all complex Hadamard matrices at these orders. The defect was computed numerically for three single replacements, at $v=e^{0.9i}$ in orders $7$, $31$ and $47$; it is two, one more than the family the replacement lies on. At order $7$ an exact computation at a separate algebraic point shows that the extra direction is obstructed at second order (Remark in Section~\ref{sec:small}).

% Body for \input{core.tex}. Load amsmath, amssymb and amsthm.
\theoremstyle{plain}
\newtheorem{pOneTheorem}{Theorem}
\newtheorem*{pOneProp}{Proposition}
\theoremstyle{definition}
\newtheorem*{pOneExample}{Example}
\theoremstyle{remark}
\newtheorem*{pOneRemark}{Remark}
\theoremstyle{plain}

\section{Independent deformations of a real Hadamard core}

A complex Hadamard matrix of order \(p\) has entries in the unit circle
\(\mathbb T\) and satisfies \(HH^*=pI_p\). A real one has entries in
\(\{1,-1\}\). Equivalence allows permutations and multiplication by unit
scalars on rows and columns. Dephasing makes the first row and column all
ones. A matrix already in this form is normalized. We give the equivalence
classes the quotient topology. Write \(d(H,H')\) for the number of entries
in which the two matrices differ.

By \(k\) independent parameters we mean a real analytic family on an
open box of \(k\) angles whose dephasing is an embedding of rank \(k\)
and whose map to equivalence classes is a topological embedding.
Our construction gives such a box inside a torus. We distinguish these
two domains because permutations can identify distant points of the torus.
For earlier prime-order families see Petrescu \cite{Petrescu} and
Sz\H{o}ll\H{o}si \cite{Szo17}.

Put \(G=\mathbb F_2^3\) and let \(\widehat G\) consist of the characters
\(x\mapsto(-1)^{a\cdot x}\), \(a\in G\). The Walsh matrix \(W_8\) has
rows indexed by \(x\), columns by \(\chi\), and entries \(\chi(x)\),
with zero and the trivial character first. A \emph{frame} in a normalized
real Hadamard matrix of order \(N\) consists of the first column
(the border) and seven further columns which, in a suitable order,
have only rows of \(W_8\) on these eight columns. Frames are disjoint
when their nonborder columns are disjoint. If \(m_x\) counts rows of
type \(x\), orthogonality to the border gives
\(\sum_x m_x\chi(x)=0\) for \(\chi\ne 1\). Character inversion gives
\(m_x=N/8\) for every \(x\).

Write \(\mathrm{GH}(n;G)\) for a generalized Hadamard matrix of
\emph{order} \(n>1\) over \(G\), so the differences of any two distinct
rows contain every group element \(n/8\) times. The index is \(n/8\).
Equivalently, each of the seven entrywise nontrivial character images is
a real Hadamard matrix (cf.\ \cite[Section 2.10]{DF}).
Indeed, their row inner products are precisely
the nonconstant Fourier coefficients of the difference counts. Being
square, these images also have orthogonal columns.

\begin{pOneTheorem}\label{p1:frames}
Let \(p=N-1\). From \(k\ge1\) disjoint frames in a normalized real
Hadamard matrix of order \(N\) one obtains complex Hadamard matrices
\(H(v)\) of order \(p\), \(v\in\mathbb T^k\), satisfying
\[
 d(H(v),H(v'))=N\,\#\{j:v_j\ne v'_j\}.
\]
The supports of the parameters are fixed and pairwise disjoint.
The dephased torus is analytically embedded, and on some open box
the \(k\) parameters are independent. The box can also be chosen so
that no two distinct points are equivalent after taking an adjoint.

In particular, if \(N=8^s b\), \(s\ge1\), \(b>1\), and a
\(\mathrm{GH}(N/8^j;G)\) exists for every \(1\le j\le s\), one may take
\[
 k=\sum_{j=1}^s N/8^j=(N-b)/7 .
\]
Already \(s=1\) gives \(N/8\) parameters.
\end{pOneTheorem}

\begin{proof}
\emph{The real arrays.}
For \(D\) a \(\mathrm{GH}(n;G)\), add constants to columns to make
its first row zero. Take any normalized real Hadamard \(R\) of order
\(n\), for instance a normalized character image. With rows
\((x,i)\in G\times\{1,\ldots,n\}\) and \(1\le j\le n\), form
\begin{equation}\label{p1:real}
 C_{1,j}(x,i)=R_{ij},\qquad
 C_{\chi,j}(x,i)=\chi(x+D_{ij})\quad(\chi\ne1).
\end{equation}
The real array in \eqref{p1:real} comes from the mixed orthogonal
array construction of Wang and Wu
\cite{WangWu}, in the form recorded in the proof of
\cite[Lemma 2]{Pang}, followed by expansive replacement
\cite[Lemma 5]{Expand}. The mixed columns are \(i\) and the \(n\)
symbols \(x+D_{ij}\). We replace each symbol by its nonconstant
contrasts and include one constant column. Our contribution here is
to use the resulting frames to construct complex Hadamard families
of order \(8n-1\) with one independent parameter per frame.

In \eqref{p1:real}, summing over \(x\) gives orthogonality for
different characters.
For equal characters the remaining inner products are eight times those
in \(R\) or in a character image of \(D\). The row \((0,1)\) and column
\(C_{1,1}\) are all ones. For each \(j\), the seven nontrivial columns
together with this border read \(W_8\) at \(x+D_{ij}\). Any frames in
\(R\) persist on the trivial-character columns, with rows repeated eight
times. Starting at \(b\) with a normalized character image and applying
\eqref{p1:real} successively proves the count. We perform all these real
constructions before making a single deletion.

\emph{The complex core.}
Delete the first row and column of the final real matrix, leaving \(K\).
Write \(J\) for an all-ones matrix of the indicated size and
\(\mathbf 1\) for an all-ones column. Then
\[
 KK^T=NI_p-J,\qquad K\mathbf 1=K^T\mathbf 1=-\mathbf 1 .
\]
Set \(t=N^{-1/2}\), \(\alpha=\sqrt{1-1/N}\) and \(A=\alpha K+itJ\).
Its entries have modulus one, its mixed Gram terms cancel, and
\(-\alpha^2+pt^2=0\), so \(AA^*=pI_p\). This is the two-entry
construction in \cite[Theorem 3.4.5]{SzoThesis} up to phases and
choice of signs.

On any frame the seven nonzero types in the surviving columns of \(A\)
form \(\alpha K_7+itJ_7\), where \(K_7\) is the core of \(W_8\).
Their row sums and row Gram are
\[
 \rho=-\alpha+7it,\qquad (8-\epsilon)I_7+\lambda J_7,\qquad
 \epsilon=8/N,\quad \lambda=\epsilon-1 .
\]
This follows from \(K_7K_7^T=8I_7-J_7\) and its line sums \(-1\).
The zero type, if still present, is the constant row with entry
\(\alpha+it\). The same \(\epsilon\) applies to every inherited frame.

\emph{A seven-column replacement.}
Choose \(f\in\mathbb T\) with \(f+\bar f=\epsilon-2\), taking positive
imaginary part. For \(v\in\mathbb T\) use the block form inspired by
Petrescu's array \cite{Petrescu,Szo17},
\[
 P(v)=\begin{pmatrix}X&Y&T\\Y&X&T\\T^T&T^T&D_0\end{pmatrix},
 \quad
 X=\begin{pmatrix}1&v\\ f\bar v&1\end{pmatrix},\quad
 Y=\begin{pmatrix}f&-v\\-f\bar v&f\end{pmatrix},
\]
\[
 T=\begin{pmatrix}1&f&1\\f&1&1\end{pmatrix},\qquad
 D_0=\begin{pmatrix}1&-f&f\\-f&1&f\\f&f&-1\end{pmatrix}.
\]
Both line sums equal \(\delta=3+2f\). For clarity, multiplication using
\(X+Y=(1+f)I_2\) and \(f\bar f=v\bar v=1\) gives
\begin{align*}
 XX^*+YY^*&=4I_2, & XY^*+YX^*&=(\epsilon-4)I_2,\\
 TT^*&=(3-\lambda)I_2+\lambda J_2, &
 (1+f)\bar T+TD_0^*&=\lambda J_{2\times3},\\
 2T^T\bar T+D_0D_0^*&=(8-\epsilon)I_3+\lambda J_3 .
\end{align*}
Thus \(P(v)P(v)^*=(8-\epsilon)I_7+\lambda J_7\).
Since \(|\delta|^2=|\rho|^2=1+6\epsilon\), the factor
\(\eta=\rho/\delta\) is unimodular. Replace every occurrence of each
nonzero type by the corresponding row of \(\eta P(v)\), using any
fixed bijection of the seven types with the seven rows.
The Gram on these columns is unchanged, also between repeated types
and against the constant row, by the row sums. Row Grams add over
disjoint column sets, so the replacements are simultaneous with
independent choices of \(v\).

Only the zero type lost a row. Four entries of \(P\) are \(\pm v\)
and four are \(\pm f\bar v\), each occurring \(N/8\) times in the
replacement. All eight change whenever \(v\) changes. This proves the
distance formula in the displayed representatives.

\emph{Independence modulo equivalence.}
Each phase orbit has a unique dephased representative, with entries
\(H_{ia}H_{11}/(H_{i1}H_{1a})\).
In each block choose occurrences of types numbered \(1,5\) in \(P\)
and use columns numbered \(2,7\) in the block. The cross ratio
\[
 \frac{P_{12}P_{57}}{P_{17}P_{52}}=\frac{v\cdot f}{1\cdot f}=v
\]
is unchanged by the rotation and by all row and column phases.
Together these ratios give an analytic left inverse to the dephased
map \(F\) on the ambient entry torus. Hence \(F\) is an
embedding with injective derivative everywhere.

Permuting rows and columns and then dephasing defines a finite group
action on normalized matrices, since permutations normalize the phase
action. Its orbits correspond to equivalence classes. Adjoin also
the adjoint, which interchanges the two permutation groups and
normalizes the phase action. For each element \(g\) of this finite
group either \(gF=F\) identically or its coincidence set with \(F\)
is closed with empty interior by real analyticity on the connected
torus. Choose a point off the union of the latter sets. For each
element moving its image, separate that image and its translate by
disjoint neighborhoods. By continuity and finiteness a small closed
angle box about the point has image disjoint from all such translates.
The remaining elements fix the image pointwise. The box therefore
injects into the quotient, also under the original equivalence.
Compactness and the Hausdorff property of a finite quotient give
a homeomorphism onto its image. Take the interior.
\end{proof}

\section{A fixed group of order eight}

The order of the group matters here. De Launey and Dawson
\cite{DD} obtain \(\mathrm{GH}(kq;\mathbb F_q^+)\) for a given
ordinary Hadamard order \(k\) and sufficiently large odd prime powers
\(q\). There are also infinite families for a fixed group. For example,
de Launey's recursion \cite[Theorem 3.1.5]{Lampio} starting at
\(\mathrm{GH}(8;G)\) gives \(\mathrm{GH}(8\cdot7^j;G)\) for
all \(j\ge0\). Here we prescribe an arbitrary odd part while keeping
the same seven binary characters.

\begin{pOneTheorem}\label{p1:gh}
For each odd \(u\ge1\) there is an integer \(E(u)\ge3\) such that
a \(\mathrm{GH}(2^e u;\mathbb F_2^3)\) exists for every \(e\ge E(u)\),
where
\[
 E(u)=O\bigl(\log u/\log\log u\bigr)\qquad(u\longrightarrow\infty).
\]
An elementary version of the construction gives \(E(u)=o(\log u)\).
\end{pOneTheorem}

\begin{proof}
\emph{Field tables.}
For \(m\ge3\), project the multiplication table of \(\mathbb F_{2^m}\)
onto \(G\) by any surjective binary linear map. Two distinct rows have
uniform differences because multiplication by their nonzero index
difference is bijective. We can also multiply orders by taking tensor
products with labels added in \(G\). Each character image is the usual
Kronecker product.

\emph{A table with four Hadamard quarters.}
We need a \(\mathrm{GH}(2L;G)\) whose four \(L\)-square blocks are
all \(\mathrm{GH}(L;G)\). Take \(L=64\) and
\(F=\mathbb F_2[t]/(t^7+t+1)\), writing \(t\) also for the residue.
The polynomial has no root in \(\mathbb F_2\). A root of degree two
would satisfy \(t^3=1\) and one of degree three would satisfy \(t^7=1\),
both impossible. This proves irreducibility. Write \(\mathrm{Tr}\)
for absolute trace and set
\[
 S=\langle 1,t,t^3\rangle_{\mathbb F_2},\qquad c=1+t^6 .
\]
The trace extracts the constant coefficient. Indeed
\(\mathrm{Tr}(1)=1\) and Newton's identities for the seven conjugates
give zero power sums in degrees one through six (the degree-six
identity has constant term \(6\) in characteristic two).
Represent \(\sum b_i t^i\) by \(\sum b_i2^i\). Multiplication with
\(t^7=t+1\) verifies the seven divisions below.
\[
\begin{array}{c|rrrrrrr}
 a\in S\setminus\{0\}&1&2&3&8&9&10&11\\ \hline
 c/a&65&97&63&121&9&75&37
\end{array}
\]
In particular \(\mathrm{Tr}(c/a)=1\) throughout.

Label cell \((x,y)\) by the three traces of \(xy,txy,t^3xy\).
The nontrivial character images have entries
\((-1)^{\mathrm{Tr}(axy)}\), \(0\ne a\in S\).
The trace pairing is nondegenerate since
\(\mathrm{Tr}(z z^{-1})=1\) for \(z\ne0\). Thus the full images
are Hadamard by character orthogonality. Split rows by
\(\mathrm{Tr}(x)\) and columns by \(\mathrm{Tr}(cy)\).
A nonzero difference \(h\) of two rows in one half has trace zero,
so \(ah\notin\{0,c\}\). The character of \(y\) with coefficient
\(ah\) is nontrivial on the kernel of \(\mathrm{Tr}(cy)\), whose
annihilator is \(\{0,c\}\). Its sum vanishes on both cosets.
This proves the assertion about quarters. In any one image write
\[
 \begin{pmatrix}E&F_1\\ K&M\end{pmatrix},\qquad
 EK^T+F_1M^T=0 .
\]
This common table implements cancellation in all seven images.
No single element of \(G\) has sign \(-1\) under all seven characters.

\emph{Lists and products.}
We adapt the polynomial constructions of
Kolpakov \cite[Lemmas 4 and 5]{Kolpakov} and Young
\cite[Section 2.1]{Young} for ordinary Hadamard matrices.
We require one common array of group
labels. A list of length \(a\) and width \(w\) consists of \(a\)
full \(w\)-square label arrays whose images \(V_i\), in each
nontrivial character separately, satisfy
\begin{equation}\label{p1:para}
 V(z)=\sum_{i=0}^{a-1}V_i z^i,\qquad V V^*=waI_w,\qquad
 V^*(z)=V(z^{-1})^T .
\end{equation}
Also \(V^*V=waI_w\), by inversion over \(\mathbb R(z)\) for \(a>0\).
Allow the empty list with zero polynomial. Structural zeros in
intermediate matrices are distinct from the group label \(0\), whose
image is \(+1\). In each operation below a unique product contributes
to each final coefficient entry, independently of the character.
Adding the labels of its factors gives that entry before projection.

The field tables supply length one at every dyadic width \(w\ge8\).
For \(a>0\), substitute a cyclic permutation matrix of order \(a\)
for \(z\), interpreting \(V_i z^i\) as a Kronecker product. The powers
partition the positions of the \(a\)-square, and the transpose of the
shift is its inverse. Hence \eqref{p1:para} gives a
\(\mathrm{GH}(wa;G)\).

Given lists \(V,U\) of positive lengths \(a,b\) at width \(w\), form
\begin{equation}\label{p1:prod}
 V(z^{wb})\,\operatorname{diag}(1,z^b,\ldots,z^{(w-1)b})\,U(z).
\end{equation}
Its Gram is \(w^2abI_w\). Every degree from zero to \(wab-1\) is
uniquely \(wbi+bj+k\), with \(0\le i<a,\ 0\le j<w,\ 0\le k<b\).
This selects the two degrees and the intermediate index, giving a
list of length \(wab\) at unchanged width.

\emph{Exact addition.}
For \(a,b\ge0\) at the same dyadic width \(w\ge8\), we obtain
length \(n=a+b\) at width \(2Lw^2\). The case \(n=0\) is empty.
Otherwise put
\[
 A=V(z)\otimes I_w,\qquad B=z^a I_w\otimes U(z),\qquad
 T^\#=z^{n-1}T^* .
\]
In each character image form the sparse matrix
\begin{equation}\label{p1:add}
 P=\begin{pmatrix}
 E\otimes A& F_1\otimes B\\
 K\otimes B^\#& M\otimes A^\#
 \end{pmatrix}.
\end{equation}
We have \(AA^*=A^*A=waI\), \(BB^*=B^*B=wbI\), and \(AB=BA\)
because the active factors differ. Thus the two diagonal blocks of
\(PP^*\) are \(LwnI\) by the quarter Grams. The upper right is
\[
 z^{1-n}\bigl(EK^T\otimes AB+F_1M^T\otimes BA\bigr)=0 .
\]

Index columns by \((d,\ell,i,j)\) where \(d\) is the block bit,
\(1\le\ell\le L\), and \(i,j\in\mathbb Z/w\mathbb Z\).
Group them by \((\ell,i+j)\), giving \(Lw\) groups of size \(2w\).
In each row at each degree from zero to \(n-1\) there is exactly one
nonzero entry per group. Indeed, the active degree intervals on the
left and right are respectively
\[
\begin{array}{c|cc}
 &\text{left}&\text{right}\\ \hline
 \text{top}&[0,a)&[a,n)\\
 \text{bottom}&[0,b)&[b,n)
\end{array}
\]
by reversal about degree \(n-1\). In the unique active block the
identity factor fixes one of \(i,j\), the other runs freely, and every
\(\ell\) occurs. This argument also covers an empty interval.

Right multiply within each group of columns by the corresponding
image of a fixed \(\mathrm{GH}(2w;G)\) from the field construction.
Each output coefficient entry now receives exactly one nonzero
product. The Gram is multiplied by \(2w\), giving \(2Lw^2nI\).
This proves exact addition, with no requirement on column counts
before the right multiplication.

\emph{Controlling the width.}
Add two singletons at width eight to obtain length two at
\(w_1=2L\cdot8^2=2^{13}\). Add a singleton at this width to get
length three at \(W=2Lw_1^2=2^{33}\). We therefore have lengths
one and three at width \(W\). Starting at length one, each use of
\eqref{p1:prod} with one of these two lists multiplies the length
by \(W\) or \(3W\). Thus all \(W^i(3W)^j\), \(i,j\ge0\), are
available at the same width.

Following the sparse representation strategy of Mark \cite{Mark},
apply Krenn, Suppakitpaisarn and Wagner \cite[Theorem 1(U)]{KSW}.
Their upper bound applies to multiplicatively independent integer
bases greater than one with a finite digit set representing all
positive integers. Our bases \(W,3W\) are independent by their
valuations at three and two. The digits \(0,\ldots,W-1\) suffice
by ordinary base \(W\). The theorem gives \(O(\log u/\log\log u)\)
nonzero terms for large \(u\). Repeating each monomial according to
its digit costs at most a fixed factor \(W-1\). Thus \(u\) is a
sum of \(r=O(\log u/\log\log u)\) available lengths.

Pad with empty lists to \(2^h\) summands, \(h=\lceil\log_2 r\rceil\),
and add in a balanced binary tree. From \(w'_0=W\) the widths satisfy
\(w'_{j+1}=2L(w'_j)^2\), whence
\[
 \log_2 w'_h=2^h\log_2 W+(2^h-1)\log_2(2L)<80r .
\]
Cyclic evaluation gives order \(w'_h u\). Take
\(E(u)=\log_2 w'_h+3\). For every \(e\ge E(u)\) tensor with a field
table of order \(2^e/w'_h\). The three extra bits ensure that this
order is at least eight. For bounded \(u\) we can simply add \(u\)
singletons.

\emph{Elementary alternative.}
Fix \(0<\delta<1\). The number \(\theta=\log_W(3W)\) is irrational.
Some finite set of nonnegative multiples of \(\theta\) has all circular
gaps modulo one smaller than \(-\log_W(1-\delta)\). Indeed, by the
pigeonhole principle there is a positive multiple at arbitrarily small
nonzero distance \(\xi\) from an integer. Taking its multiples from
zero through \(\lfloor1/\xi\rfloor\) gives gaps at most \(\xi\).
For large \(m\) take the point \(j\theta\) just preceding or equal to
\(\log_W m\) modulo one. Then \(i=\lfloor\log_W m-j\theta\rfloor\)
is nonnegative since \(j\) is bounded, and
\[
 (1-\delta)m<W^i(3W)^j\le m .
\]
Successive subtraction, using ones for the bounded remainder, needs
at most \(\log u/\log(1/\delta)+O_\delta(1)\) summands. Taking the
limsup of the minimum count divided by \(\log u\), then letting
\(\delta\) decrease to zero, gives \(r=o(\log u)\). The same tree
proves the elementary assertion.
\end{proof}

\paragraph{Other fixed binary ranks.}
Theorem~\ref{p1:gh} holds over \(\mathbb F_2^d\) for each fixed
\(d\ge1\), with constants depending on \(d\).
To construct the split table, take the \(2^d-1\) nonzero binary
linear forms in \(d\) indeterminates. Their reciprocals are linearly
independent over \(\mathbb F_2\). Indeed, clear denominators in any
nonempty sum and reduce modulo a participating form. Only the product
of the other forms survives, and it is nonzero since the quotient is
a domain. Thus the product of all the forms and all the cleared
nonempty reciprocal sums is a nonzero polynomial. Choose \(r>d\)
so that \(2^r\) exceeds its degree in each variable. By the univariate
root bound applied successively, the polynomial has a nonzero value
over \(\mathbb F_{2^r}\). The specialized forms are then the nonzero
elements of a \(d\)-space \(S\) and their reciprocals remain
independent.

Extend the binary linear functional taking value one on each
reciprocal from their span to the whole field. The absolute trace
pairing is nondegenerate since the trace polynomial is nonzero of
degree less than \(2^r\) and multiplication by a nonzero element is
bijective. Thus the functional is \(z\mapsto\mathrm{Tr}(cz)\) for
some \(c\), giving \(\mathrm{Tr}(c/a)=1\) for every nonzero \(a\in S\).
Use the labels \((\mathrm{Tr}(a_i xy))_{i=1}^d\) for a basis
\((a_i)\) of \(S\). Split by \(\mathrm{Tr}(x)\) and \(\mathrm{Tr}(cy)\)
as before. A nonzero row difference \(h\) within one half has trace
zero, so \(ah\notin\{0,c\}\) for nonzero \(a\in S\). The character
sum therefore vanishes on both column cosets. This gives the four
quarters with \(L=2^{r-1}\).

Start at width \(2^d\), so the field tables for the column groups
of size \(2w\) are always available. Addition at width \(2^m\)
now gives width exponent \(2m+r\) in place of \(2m+7\).
The same two additions give a fixed initial width \(W\) for lengths
one and three. In the balanced tree the constant \(80\) is replaced
by \(2(\log_2 W+r)\), which depends only on \(d\).
Reserve \(d\) bits for the final tensor with a field table.

\section{Prime orders}

\begin{pOneTheorem}\label{p1:primes}
There are absolute constants \(C,c>0\) such that for all sufficiently
large \(X\), at least
\[
 X\exp\bigl(-C\log X/\log\log X\bigr)
\]
primes \(X/2<p\le X\) admit complex Hadamard families with at least
\[
 \frac{p+1}{7}\left(1-\exp\bigl(-c\log X/\log\log X\bigr)\right)
\]
independent parameters. Each parameter changes exactly \(p+1\)
entries in the constructed representatives, on disjoint supports.
For infinitude with linearly many parameters it suffices to use the
elementary construction of Theorem~\ref{p1:gh} and Linnik's theorem.
\end{pOneTheorem}

\begin{proof}
Put \(T=\log X/\log\log X\) and \(Q=2^{\lceil BT\rceil}\) for
a sufficiently large fixed \(B\). We give the prime estimate with
the exceptional-character issue explicit. For a character \(\chi\)
write \(\vartheta(x,\chi)=\sum_{\ell\le x,\ \ell\ {\rm prime}}
\chi(\ell)\log\ell\). Use Gallagher's estimate \cite{Gallagher}
in the formulation of Montgomery and Vaughan
\cite[Theorem 28.16]{MV}. For absolute \(c_0\ge1\), sufficiently
large fixed \(\kappa\) and \(1<Q^{6c_0}\le x\), set
\(y=\log x/\log Q\). With \(e_0(\chi)\) the principal character
indicator, the estimate is
\[
 \sum_{q\le Q}\ \sum_{\chi\bmod q}^{*}
 \left|\vartheta(x,\chi)-e_0(\chi)x\right|
 \ll x\bigl(e^{-y/\kappa}+y^2/Q\bigr),
\]
where the star selects primitive characters. If there is an exceptional
real zero \(\beta\) with \(1-\beta<1/(\kappa\log Q)\), the exceptional
summand is replaced by
\(\left|\vartheta(x,\chi_1)+x^\beta/\beta\right|\)
and the bound becomes
\[
 \ll (1-\beta)(\log x)x\bigl(e^{-y}+y/Q\bigr).
\]
For \(x=X,X/2\) the range condition holds eventually,
\(y\asymp\log\log X\), and both bounds are \(o(x)\), since
\((1-\beta)\log x\le y/\kappa\) in the second case.

Restrict the sum to conductors dividing \(Q\). None of these can
be exceptional for large \(X\). Indeed, every real character modulo
a power of two factors through modulus at most eight. Every unit
congruent to one modulo eight is a square modulo \(2^h\) for \(h\ge3\).
A square root \(z\) modulo \(2^h\) lifts using either \(z\) or
\(z+2^{h-1}\) modulo \(2^{h+1}\), since \(z\) is odd. A real
character kills squares. The finitely many resulting nonprincipal
primitive \(L\)-functions are nonzero at one and the zeta function
has a pole there, so their real zeros stay away from one.

Every character modulo \(Q\) is induced by a unique primitive
character of conductor dividing \(Q\), each used once. Only the
conductor-one character loses a prime term, at two. Orthogonality
therefore gives
\[
 \sum_{\substack{\ell\le x,\ \ell\ {\rm prime}\\
                  \ell\equiv-1\pmod Q}}\log\ell
 =\frac{x+o(x)}{\varphi(Q)} .
\]
Subtract at the two endpoints and use
\(\log\ell=\log X+O(1)\) in the interval. The number of primes
is \((1+o(1))X/(2\varphi(Q)\log X)\), at least \(X\exp(-CT)\)
for a suitable \(C\).

Write \(p+1=2^j u\) with \(u\) odd. By Theorem~\ref{p1:gh},
\(E(u)\le C_0T\) uniformly for \(u\le X+1\) and large \(X\),
by eventual monotonicity of \(\log x/\log\log x\) and enlargement
of the constant for small \(u\). Choose \(B>C_0+4\) and
\(s=\lfloor T\rfloor\). For every counted prime,
\(j-3s\ge E(u)\). Thus Theorem~\ref{p1:frames} applies down to
\(b=(p+1)/8^s>1\), giving
\(k=(p+1)(1-8^{-s})/7\), as required.

For infinitude alone, take a prime \(p\equiv-1\bmod 2^h\)
with \(p\le 2^{Ah}\) for an absolute \(A\), by Linnik's theorem
\cite[Theorem 28.18]{MV}. These primes are unbounded since
\(p\ge2^h-1\). The elementary bound \(E(u)=o(\log u)\)
gives \(E(u)=o(h)\) uniformly for the odd parts \(u\le2^{Ah}+1\)
(split off bounded \(u\)). Hence \(j-3\ge E(u)\) eventually.
Even one layer gives \((p+1)/8\) parameters.
\end{proof}

\subsection*{A stronger count using smooth summands}

For \(x>0\) let \(\ell(x)\) be the number of binary logarithms
needed to reach a value at most two. Write \(\lg=\log_2\).

\begingroup
\renewcommand{\thepOneTheorem}{\ref*{p1:primes}$'$}
\renewcommand{\theHpOneTheorem}{stronger}
\addtocounter{pOneTheorem}{-1}
\begin{pOneTheorem}\label{p1:stronger}
In Theorem~\ref{p1:gh} one can take \(E(u)=O(4^{\ell(u)})\).
There are absolute constants \(C,c>0\) such that for all sufficiently
large \(X\), at least
\[
 \frac{X}{\log X}\exp\bigl(-C4^{\ell(X)}\bigr)
\]
primes \(X/2<p\le X\) admit complex Hadamard families with at least
\[
 \frac{p+1}{7}\left(1-\exp\bigl(-c4^{\ell(X)}\bigr)\right)
\]
independent parameters. Each parameter changes exactly \(p+1\)
entries in the constructed representatives, on disjoint supports.
\end{pOneTheorem}
\endgroup

The gain over Theorem~\ref{p1:primes} is in the prime count.
That theorem gives a smaller relative deficit in the parameter bound.

For real Hadamard orders with prescribed odd part \(u\), Kolpakov
\cite[Theorem 1]{Kolpakov} gives \(O(3^{\ell(u)})\) doublings.
Under Dirichlet GRH the author obtained \(O(2^{\ell(u)})\)
\cite[Theorem 1]{KlineBaseTwo}. Young
\cite[Theorems 1.1 and 2.1]{Young} gives \(3\ell(u)+O(1)\)
doublings and the corresponding bound on the binary logarithm of the width
for packets of exact length. Ja\v{s}kovi\v{c}
\cite[Theorem A]{Jaskovic} gives \(2\ell(u)+O(1)\) doublings even
for symmetric matrices. These real bounds are stronger, but they
do not supply common group labels for all seven character images.
Our contribution here is to transfer Kolpakov's recursion and
digit matching to the lists built from the split table. In version
three of \cite{Kolpakov}, Lemma 6 gives \(W(t)\le3W(B)+2\) by
smooth summands, and Sections 4.1–4.2 recover exact lengths by
successive congruences. Each product in \eqref{p1:prod} now costs a
whole factor of the width. We pay for these factors by allowing a
slowly varying fraction of extra binary digits.

\begin{proof}
\emph{Width and length.}
Measure width \(2^m\) by its exponent \(m\ge5\). For the rest of the proof we use only widths \(2^m\) with integer \(m\ge5\). We can increase
\(m\) by any integer at least three by tensoring every coefficient
with the same field table, since this multiplies the width and
the Gram scalar by the same factor. We can also multiply the length
by \(2^r\) for any integer \(r\ge3\) without changing \(m\).
It suffices to do this for \(r=3,4,5\), since they generate all
integers at least three by addition. For each of these values,
\(d=2^r\) divides \(2^m\). Partition the columns into groups of
\(d\). In each image take \(V(z^d)\) and right multiply on each
group by
\[
 \operatorname{diag}(1,z,\ldots,z^{d-1})\,H_d ,
\]
where \(H_d\) is the same character's image of a field table.
Degree \(di+j\), \(0\le j<d\), selects column \(j\) within the group
of coefficient \(i\), independently of the character. Each entry
therefore comes from one product, and the Gram is multiplied by \(d\).
Finally, two lengths at exponent \(m\) add at exponent \(2m+7\)
by \eqref{p1:add}.

For \(s=\lg n\) define
\[
 H(n)=\max\{0,\lfloor s(1/16-1/\sqrt{\lg s})\rfloor\}
 \quad(s>1),\qquad H(1)=H(2)=0 .
\]
For each integer \(t\ge1\) let \(w(t)\) be the least integer \(M\)
such that every integer \(1\le n<2^t\) has a list of width exponent
at least five and at most \(M\), of length \(2^e n\) for some integer
\(0\le e\le H(n)\). Let \(f(t)\) be the analogous bound for exact
length \(n\). Both functions are nondecreasing. The list construction
in Theorem~\ref{p1:gh} before cyclic evaluation works also for even
targets. The sparse representation and balanced tree thus give
\(w(t)\le f(t)=O(t/\lg t)\).

\emph{Three smooth summands.}
For large \(n\) write \(n=u_1+u_2+u_3\), with all \(u_i\) positive
and all their prime factors at most \(Y=s^\kappa\).
As in \cite{Kolpakov}, apply Drappeau and Shao
\cite[Theorem 2.4]{DS} with \(k=1\), three variables,
\(x=N=n\) and \(y=(\log n)^\kappa\le Y\), using natural logarithms
in \(y\). Fix \(\kappa>\max\{C(1),3\}\) in their notation.
They allow three variables in degree one and their (2.2) gives
\(\alpha\to1-1/\kappa>2/3\) for the saddle point. By their
Propositions 8.2 and 8.4 the real factor
\(\Gamma(1+\alpha)^3/\Gamma(3\alpha)\) and the product of local
factors are bounded away from zero. The error added to their product
is \(O(u_y^{-1})=o(1)\) since \(u_y^{-1}\le\log y/\log n\)
by their (2.6). Hence the count is positive.

Put \(B=\lceil4\kappa\,\lg s\rceil\), \(m=w(B)+3\).
In each summand, group prime factors until the product first reaches
\(Y\), then start again. Merge any short tail into the last group.
Keep a summand below \(Y\) as one group, including \(1\).
At the first crossing the product is below \(Y^2\), so even after
merging each group product \(v\) is below \(Y^3<2^B\).
Use \(w(B)\) for each group and raise all width exponents to \(m\).
For a summand with \(g\) groups, \eqref{p1:prod} gives length
\(2^a u_i\) with \(a\le(g-1)m+\sum_v H(v)\).

If \(g\ge2\), each \(v\ge Y\), so \(g\le s/(\kappa\,\lg s)\) and
\(gm=O(s/\lg B)\) since \(m=O(B/\lg B)\). For large \(s\) the
positive branch of \(H(v)\) applies uniformly. As \(\lg v<B\)
and \(\sum_v\lg v\le s\), we get
\[
 \sum_v H(v)\le s\left(\frac1{16}-\frac1{\sqrt{\lg B}}\right),
 \qquad
 H(n)-a\ge s\left(\frac1{\sqrt{\lg B}}-\frac1{\sqrt{\lg s}}
                  -O\left(\frac1{\lg B}\right)\right)-1 .
\]
The lower bound tends to infinity since \(\lg B=o(\lg s)\).
For \(g=1\) we have \(a=O(B)\), also leaving at least three bits.
Scale each length to \(2^{H(n)}u_i\) at width exponent \(m\).
Add in two rounds with an empty fourth list. The width exponent is
\(4m+21\). Since \(s<t\), monotonicity and absorption of bounded
cases give, for a constant \(C_1\ge1\),
\begin{equation}\label{p1:relax}
 w(t)\le 4w(\lceil C_1 \lg t\rceil)+O(1).
\end{equation}

We record the iteration estimate used twice below. For fixed
\(C_2\ge1\), iterate \(t\mapsto\lceil C_2(\lg t)^2\rceil\)
down to a sufficiently large fixed threshold. Choose \(A\ge1\)
with \(A\ge C_2(\lg A+2)^2+1\) and take the threshold at least
\(4A\). If the current argument is at most \(Ax^2\) with \(x\ge2\),
the next is at most \(A(\lg x)^2\), since
\(\lg(Ax^2)\le(\lg A+2)\lg x\). Start with \(x=t\) and replace
\(x\) by \(\lg x\) each time. At most \(\ell(t)\) steps suffice.
With \(C_2\ge C_1\) this also bounds the depth in
\eqref{p1:relax}, so summing the geometric progression gives
\[
 w(t)=O(4^{\ell(t)}),\qquad 4^{\ell(t)}=o(\lg t).
\]
Indeed \(\ell(t)=o(\log\log t)\), as three iterations leave
\(O(\log\log\log t)\) and each further step above two decreases
the argument by at least one.

\emph{Matching low digits.}
For any positive odd \(h<2^t\) we first obtain length \(2^e h\) with
\[
 e=O((w(t)+1)\lg t),\qquad
 \text{width exponent at most }4w(t)+O(1).
\]
Bounded \(h\) can use exact lists. Otherwise let \(s=\lg h\) and
take the largest power of two \(R\le s/4\), so \(R>s/8\).
Beginning with \(P=1\), for \(a=1,2,4,\ldots,R/2\) choose the least
positive \(z\equiv hP^{-1}\pmod{2^{2a}}\) and replace \(P\) by \(Pz\).
The product stays odd, so the inverse exists. Before each step
\(P\equiv h\bmod 2^a\), initially by oddness. Hence
\(z=1+2^a v\) with \(0\le v<2^a\), and the new product matches
\(h\) modulo \(2^{2a}\). For \(v>0\) and \(a\ge4\), use \(w(t)\)
to get length \(2^b v\) with \(b\le H(v)\le a/16\).
Since \(a-b\ge15a/16>3\), scale by \(2^{a-b}\) and add a
singleton at the same width. This gives exact length \(z\) at
width exponent at most \(2w(t)+7\). The cases \(v=0\) or \(a<4\)
use bounded exact lists.

Raise all these lists to a common width exponent \(J=2w(t)+O(1)\),
chosen at least three above both \(w(t)\) and every exponent needed
for the factors. Their product has length \(2^eP\) with
\(e\le J\lg R\). We have \(P\equiv h\bmod 2^R\) and
\(\lg P<2R\le s/2\) by summing \(\lg z<2a\).
Thus \(M=(h-P)/2^R\) is an integer with \(0<M<h\). Obtain length
\(2^b M\) with \(b\le H(M)\le s/16\) and raise its width exponent
to \(J\). Since \(e+R-b>s/16\), for large \(s\) we can scale to
\(2^{e+R}M\). Adding to \(2^eP\) gives \(2^eh\) at width exponent
\(2J+7\), as claimed.

\emph{Exact lengths.}
Since \(w(t)=o(\lg t)\), the exponent \(e\) just obtained is
\(o((\lg t)^2)\) uniformly in \(h\). Put \(K=\lceil(\lg t)^2\rceil\),
so eventually \(K\ge e+3\). For \(1\le n<2^t\) take \(b\) to be
its least nonnegative residue modulo \(2^K\). Use \(f(K)\) for
\(b\), allowing an empty list if \(b=0\). When \(n=b\) we are done.
Otherwise write \(n-b=2^a h\) with \(h\) odd and \(a\ge K\).
Scale the list of length \(2^e h\) by \(2^{a-e}\). Equalize the two
width exponents at three above the larger bound and add. This gives
\[
 f(t)\le\max\{2f(K),8w(t)\}+O(1).
\]
Put \(D(t)=\max\{f(t),8w(t)\}\). Eventually \(K\ge\lceil C_1\lg t\rceil\),
so \eqref{p1:relax} gives \(8w(t)\le32w(K)+O(1)\le4D(K)+O(1)\).
Thus \(D(t)\le4D(K)+O(1)\). The iteration estimate gives
\(D(t)=O(4^{\ell(t)})\). For odd \(u\ge1\) take
\(t=1+\lfloor\lg u\rfloor\le u\). Cyclic evaluation of the exact
list of length \(u\) and a final tensor with a field table allow
\(E(u)=f(t)+3=O(4^{\ell(u)})\).

\emph{Counting primes.}
Put \(T=4^{\ell(X)}\). Since \(\ell(X+1)\le\ell(X)+1\) for large
\(X\), we have \(E(u)\le C_0T\) uniformly for odd \(u\le X+1\).
Take a fixed \(B>C_0+3\) and \(Q=2^{\lceil BT\rceil}\).
Applying the growth estimate above at \(\lg X\) gives
\[
 T=4\cdot4^{\ell(\lg X)}=o(\log\log X),\qquad
 Q=(\log X)^{o(1)} .
\]
Thus \(Q\le\log x\) at both \(x=X\) and \(x=X/2\) for large \(X\).
The Siegel–Walfisz theorem in Montgomery and Vaughan
\cite[Corollary 11.21, (11.37)]{MVI} with \(A=1\) gives
\[
 \pi(x;Q,-1)=\frac{\operatorname{li}(x)}{\varphi(Q)}
       +O\bigl(x\exp(-c_1\sqrt{\log x})\bigr)
\]
for some \(c_1>0\). Since \(\varphi(Q)\le Q\), subtraction gives
\[
 \pi(X;Q,-1)-\pi(X/2;Q,-1)
 =(1+o(1))\frac{X}{2\varphi(Q)\log X}
 \ge \frac{X}{\log X}\exp(-CT)
\]
for a suitable \(C\). For each counted prime write \(p+1=2^j u\)
with \(u\) odd. Then \(j-3T\ge E(u)\), so all \(T\) layers of
Theorem~\ref{p1:frames} are available, down to
\(b=(p+1)/8^T>1\). They give
\(k=(p+1)(1-8^{-T})/7\) independent parameters. The relative
deficit is \(8^{-T}=\exp(-T\log 8)\).
\end{proof}

\begin{pOneRemark}[Gallagher's estimate]
One can also use the argument of Theorem~\ref{p1:primes}.
Keep the progression modulus \(Q\) but take the conductor cutoff
\(U=(\log X)^4\ge Q\) in \cite[Theorem 28.16]{MV}.
At either endpoint \(x\), we have \(U^{6c_0}\le x\) eventually.
With \(y=\log x/\log U\) and \(\kappa\) as in that estimate, the
ordinary and exceptional bounds divided by \(x\) are respectively
\[
 \ll e^{-y/\kappa}+y^2/U,\qquad
 \ll ye^{-y}+y^2/U .
\]
Both tend to zero. Restricting to conductors dividing \(Q\) again
excludes the exceptional character, since all real primitive
conductors in this set divide eight. Orthogonality and subtraction
give the same asymptotic count.
\end{pOneRemark}

\section{How few entries can change?}\label{sec:support}

The minimum nonempty trade size is bounded below by the order for
all complex Hadamard matrices \cite[Theorem 6.3]{CES}. At real
Hadamard orders see the row-pair deformation in
\cite[Section 11]{BA} and the rectangular changes in \cite{BN}. At prime
orders we can classify the possible equivalence classes throughout
the ball of this radius.

\begin{pOneTheorem}\label{p1:two}
For every complex Hadamard \(H\) of odd prime order \(p\), every
complex Hadamard \(H'\) with \(d(H,H')\le p\) is equivalent to
\(H\) or to \(H^*\). The same assertion holds when distance is
minimized over representatives. Thus a continuous family on a
connected domain confined to this ball has constant equivalence
class. On the box of Theorem~\ref{p1:frames}, any two points
differing in just one parameter have minimum distance \(p+1\)
over representatives.
\end{pOneTheorem}

\begin{proof}
Suppose \(r>0\) rows change. Each nonzero row difference \(w\)
is orthogonal to all unchanged rows and belongs to the span of the
\(r\) old changed rows. Those rows divided by \(\sqrt p\) are
orthonormal. Expanding in this basis and applying Cauchy--Schwarz
at coordinate \(j\) gives
\[
 |w_j|^2\le (r/p)\|w\|_2^2 .
\]
Thus \(w\) has at least \(p/r\) nonzero coordinates. With at most
\(p\) changes, equality holds in every changed row and \(r\mid p\).
The column argument is identical. Since \(p\) is prime, the support
is one full row, one full column, or a permutation. A single changed
line can only be rephased, as the orthogonal complement of all the
other lines is one-dimensional.

In the permutation case permute both matrices to put the changes on
the diagonal and rephase their rows together to make each difference
positive real. Write the results \(A,A+\Delta\), where
\(\Delta=\operatorname{diag}(d_i)\), \(d_i>0\). Subtracting the row
Grams yields
\[
 A\Delta+\Delta A^*+\Delta^2=0 .
\]
Off the diagonal, \(A_{ij}d_j=-d_i\overline{A_{ji}}\). Taking
moduli gives \(d_i=d_j\), hence \(\Delta=dI\) and \(A+dI=-A^*\).
The adjoint interchanges the left and right monomial factors, so
\(H'\) is equivalent to \(H^*\).

Common equivalence operations preserve the number of differences.
Undoing the operations on the first representative proves the
minimum-distance version. The quotient is Hausdorff by dephasing
and the finite action, so a connected subset of at most two points
is a singleton. Finally, the box excludes equivalence and adjoint
equivalence between distinct points. The lower bound \(p+1\)
therefore agrees with the upper bound of Theorem~\ref{p1:frames}
along each coordinate.
\end{proof}

\begin{pOneProp}
A frame at order \(N=p+1>8\) requires \(16\mid p+1\).
Two disjoint frames require \(64\mid p+1\).
\end{pOneProp}

\begin{proof}
Choose a column outside the frame. Its eight sums within the eight
row types have Walsh transform zero by orthogonality to all eight
columns. Each sum vanishes, so each type has even size \(N/8\).
For two disjoint frames consider the joint counts of types in
\(G\times G\). All nonconstant Fourier coefficients vanish, by
the single-frame counts when one character is trivial and by column
orthogonality otherwise. All counts equal \(N/64\).
\end{proof}

\section{Small orders and the linearized equations}\label{sec:small}

\begin{pOneExample}
At \(p=47\) use \(W_4\otimes R_{12}\), where \(W_{2^d}\) denotes
the Walsh matrix on \(\mathbb F_2^d\) and \(R_{12}\) is a normalized
real Hadamard. For an explicit choice let \(\chi\) be the quadratic
character modulo eleven, extended by zero, and
\(Q_{ij}=\chi(j-i)\) for \(i,j\in\mathbb F_{11}\). Normalize
\[
 I_{12}+\begin{pmatrix}0&\mathbf1^T\\-\mathbf1&Q\end{pmatrix}.
\]
Indeed \(Q\) is skew, \(Q\mathbf1=0\) and \(QQ^T=11I-J\).
For distinct \(i,k\) the off-diagonal sum is \(-1\) because
\((j-i)/(j-k)\) runs through all values except one as \(j\ne k\)
varies. Thus the skew block matrix has row Gram \(11I\), as needed.
Cross the four columns of \(W_4\) with the first two columns of
\(R_{12}\). The second of these two is balanced, so the eight columns
read the Walsh table on three bits, giving a parameter moving 48 entries.

At \(p=127\) project multiplication in \(\mathbb F_{16}\) onto
three binary coordinates and take \(R=W_{16}\) in
\eqref{p1:real}. In \(W_{16}\) the characters of any three-dimensional
subspace of the dual give one frame. The sixteen new frames and this
inherited frame give seventeen parameters, each moving 128 entries.
Here \(\epsilon=1/16\) also on the inherited frame.
Seventeen is maximal for disjoint frames at this order. Indeed,
eighteen frames would leave one column besides the border and their
\(18\cdot7\) nonborder columns. Choose two rows with opposite signs
in that remaining column. Their border and remaining-column
contributions cancel, and each frame contributes either \(7\) or
\(-1\) on its nonborder columns. The total is \(-18\bmod 8\),
contradicting orthogonality.
\end{pOneExample}

\begin{pOneRemark}[Defect and a second-order obstruction]
For a complex Hadamard \(H\) the defect \cite{TZ} is the dimension
of the real solution space of
\[
 \sum_j H_{hj}\overline{H_{kj}}(R_{hj}-R_{kj})=0\quad(h<k)
\]
after fixing one row and one column of \(R\) to zero. This removes
the \(2p-1\) row and column phase directions in the derivative of
\(H\circ\exp(isR)\), where the exponential and product are entrywise.
For a single replacement at \(v=e^{0.9i}\), numerical ranks give
defect two at each of \(7,31,47\). The inputs are respectively \(W_8\),
\(W_8\otimes W_4\) using the first column of \(W_4\), and the example
above, in binary Walsh order. The test counts singular values of the
real and imaginary equations on all \(p^2\) variables above
\(10^{-8}\) times the largest and subtracts the phase dimensions
from the nullity. These are pointwise numerical observations.

Here is an exact second-order check at order seven. Drop the common
scalar and put
\[
 H=P(v),\qquad \omega=i\sqrt3,\quad f=(-1+\omega)/2,\quad
 v=(13+8\omega)/19 .
\]
Pin row and column seven and list the other 36 coordinates in row
order starting at one. For each \(h<k\) put
\(c_j=H_{hj}\overline{H_{kj}}\), \(r_j=R_{hj}-R_{kj}\).
Define the corresponding two entries of \(AR\) and \(B(R)\) by
\begin{align*}
 \sum_j c_j r_j&=a+b\omega, & (AR)_{hk}&=(a,b),\\
 \sum_j c_j r_j^2&=u+w\omega, & B(R)_{hk}&=(3w,-u).
\end{align*}
Here the coordinates are real. For a twice differentiable phase arc
with exponent \(i(sR+s^2 S/2+o(s^2))\), the equations through second
order are \(AR=0\) and \(A(\sqrt3 S)=B(R)\), since the second
derivative requires \(\sum_j c_j(S_{hj}-S_{kj})=-i\sum_j c_j r_j^2\).

Let \(D\) be the exponent of \(v\) in each cell of \(P(v)\), with
\(\bar v=v^{-1}\). Let \(Z\) be the kernel vector with coordinates
\(Z_{21}=0,\ Z_{36}=1\) in the flattened list. The following are
exact elimination details for reproducing the check. The nonpivot
columns of \(A\) are 21 and 36, and \((D_{21},D_{36})=(-1,0)\).
Adjoining the three columns
\[
 B(D),\qquad B(D+Z)-B(D)-B(Z),\qquad B(Z)
\]
adds just the pivot in column 39. For specificity the entire
calculation can be made with the following rational pseudocode,
using \((a,b)(c,d)=(ac-3bd,ad+bc)\) and conjugation
\((a,b)\mapsto(a,-b)\) in the sums above.
{\small
\begin{verbatim}
reduce(M):
    i = 1
    piv = []
    for j from 1 to number_of_columns(M):
        if all M[k,j] = 0 for k >= i: continue
        swap rows i and the first k >= i with M[k,j] != 0
        row[i] = row[i] / M[i,j]
        for k != i: row[k] = row[k] - M[k,j] * row[i]
        append j to piv
        i = i + 1
    return M, piv

A = columns A(e_j) for the 36 unit vectors e_j
M, piv = reduce(A)
Z = e_36
for i from 1 to 34: Z[piv[i]] = -M[i,36]
C = B(D+Z) - B(D) - B(Z)
reduce([A | B(D) | C | B(Z)])
\end{verbatim}
}
Thus the defect here is two. For \(R=xD+yZ\) the class of \(B(R)\)
modulo the image of \(A\) equals \(y^2[B(Z)]\), nonzero for
\(y\ne0\). Only the direction of the displayed family survives to
second order at this point. This computation makes no assertion
about obstruction at the larger orders.
\end{pOneRemark}

\section*{Formal verification}
Parts of the proof are formalized in Lean~4, with no hypotheses beyond those of the statements. Lean proves the first two sentences of Theorem~\ref{p1:two}: if two complex Hadamard matrices of odd prime order $p$ differ in at most $p$ entries, the second is equivalent to the first or to the adjoint of the first, and the same holds when distance is minimized over representatives. It also proves the identity for $P(v)$ in the proof of Theorem~\ref{p1:frames}, the Gram matrix $(8-\epsilon)I+(\epsilon-1)J$ and both line sums $3+2f$, for every unimodular $f$ and $v$ with $f+\bar f=\epsilon-2$. From this it proves the Hadamard part of Theorem~\ref{p1:frames}: if a normalized real Hadamard matrix of order $p+1$ has frames with pairwise disjoint nonborder columns, the matrix obtained by the replacement on every frame is complex Hadamard, for every choice of the unimodular parameters, together with the distance formula of Theorem~\ref{p1:frames} and the fixed disjoint supports. It proves the Proposition of Section~\ref{sec:support}. Lean does not treat the independence of the parameters, the count of frames obtained from generalized Hadamard matrices, Theorems~\ref{p1:gh}, \ref{p1:primes} and~\ref{p1:stronger}, or the last two sentences of Theorem~\ref{p1:two}. The release repository lists the coverage of each numbered result.

\section*{Role of AI}
AI assisted the derivations, the computer verification, the formalization, the literature search and the exposition under the author's direction. Process-separated AI reviews checked the proofs and certificates; they are not independent expert peer review, and no independent human expert has examined the proofs. The Lean kernel checks the formal proofs. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/complex-hadamard-prime-families}} on January 2, 2027, at 08:44 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25893282}{doi:10.5281/zenodo.25893282}, was registered in the same minute. Version 1.1.0 adds Theorem~\ref{p1:stronger}, the extension of Theorem~\ref{p1:gh} to other fixed binary ranks, the formal proofs in Lean~4 in the repository, the section on formal verification, and the mentions of these in the abstract, the introduction and under Role of AI. No earlier result changed, and the numbering of the earlier results is kept. Version 1.1.0 was released on January 2, 2027, at 13:34 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25899372}{doi:10.5281/zenodo.25899372}, was registered in the same minute. Version 1.2.0 adds Lean proofs of the second sentence of Theorem~\ref{p1:two}, the distance formula and supports in Theorem~\ref{p1:frames}, and the Proposition, and updates the section on formal verification. The mathematics is unchanged. Version 1.2.0 was released on January 2, 2027, at 14:23 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25900426}{doi:10.5281/zenodo.25900426}, was registered in the same minute. This copy differs from it only in the title block and this sentence.\par}

\end{document}